\pdfoutput=1
\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage[section]{placeins}
\usepackage{xcolor}
\definecolor{ink}{RGB}{22,68,111}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,decorations.pathreplacing}
\definecolor{rust}{RGB}{163,62,30}
\definecolor{slate}{RGB}{70,84,98}
\tikzset{
  terminal/.style={circle,draw=black!85,fill=white,line width=.7pt,
    inner sep=0pt,minimum size=6.2mm,font=\small},
  ordinary/.style={rectangle,draw=black!80,fill=white,line width=.65pt,
    inner sep=0pt,minimum size=5.5mm,font=\small},
  cut/.style={fill=rust,draw=rust,text=white,line width=.9pt},
  live/.style={draw=ink,fill=ink!10,text=ink,line width=1pt},
  arc/.style={-{Stealth[length=5.5pt,width=4.2pt]},draw=black!78,
    line width=.65pt,shorten >=.7pt,shorten <=.5pt},
  patharc/.style={arc,draw=ink,line width=1pt},
  faint/.style={draw=black!40,text=black!55},
  broken/.style={arc,draw=rust,densely dashed},
  tag/.style={font=\small,text=ink,inner sep=2pt},
  block/.style={draw=black!60,fill=black!3,rounded corners=2pt,line width=.55pt},
  selected/.style={block,draw=ink,fill=ink!7,line width=.85pt},
  retired/.style={block,draw=black!30,fill=black!6,text=black!55}
}
\usepackage{algorithm}
\usepackage{algpseudocode}
\algrenewcommand\algorithmicrequire{\textbf{Input:}}
\algrenewcommand\algorithmicensure{\textbf{Output:}}
\algrenewcommand\textproc{\textsf}
\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered=true,
  pdftitle={A Nearly Single-Exponential Algorithm for Directed Feedback Vertex Set},
  pdfauthor={Jongseo Lee}]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\dfvs}{\textsc{Directed Feedback Vertex Set}}
\newcommand{\dfas}{\textsc{Directed Feedback Arc Set}}
\newcommand{\reach}{\operatorname{Reach}}
\newcommand{\dep}{\operatorname{dep}}
\newcommand{\listB}{\mathcal{L}}
\newcommand{\ls}{\log^{*}}
\newcommand{\cost}{2^{k\ls k+O(k)}}
\newcommand{\lin}{(n+m)}

\title{A Nearly Single-Exponential Algorithm for\\
Directed Feedback Vertex Set}
\author{Jongseo Lee\thanks{School of Computing, KAIST, Daejeon, South Korea. Email: \href{mailto:leejseo@kaist.ac.kr}{\texttt{leejseo@kaist.ac.kr}}}}
\date{December 13, 2026}

\begin{document}
\maketitle
\begin{abstract}
We give a deterministic algorithm for \dfvs{} running in \(\cost\lin\) time on a
digraph with \(n\) vertices and \(m\) arcs, where \(k\) is the solution size, breaking
the factorial dependence of previous parameterized algorithms. Rather than guessing a
topological ordering of a known feedback vertex set in iterative compression, we group
its vertices into depth layers defined by an extremal solution, and recover intervals
of layers recursively from their starting layers and the deletions used to process each interval. Combining this
decomposition with a counting bound on small reachable terminal sets yields the stated
running time (and the same bound for \dfas).

The proof was found by OpenAI's GPT-Astra 6.3.
\end{abstract}

\section{Introduction}\label{sec:intro}

A \emph{feedback vertex set} of a digraph \(D=(V,E)\) is a vertex set \(X\subseteq V\)
that intersects every directed cycle, or equivalently, such that \(D-X\) is acyclic. In
\dfvs{} (DFVS), we are given a digraph \(D\) with \(n\) vertices and \(m\) arcs and an
integer \(k\), and must find a feedback vertex set of size at most \(k\) or report that
none exists. DFVS is one of Karp's 21 NP-complete problems~\cite{karp} and has been
studied extensively in approximation~\cite{seymour,enss}, exact~\cite{razgon}, and
parameterized algorithms~\cite{df,cygan}.

Whether DFVS is fixed-parameter tractable with respect to \(k\) was a longstanding open
problem~\cite{df}, resolved by Chen, Liu, Lu, O'Sullivan, and Razgon~\cite{chen} with a
\(4^k k!\,n^{O(1)}\)-time algorithm. Parameterized algorithms for DFVS rely on
iterative compression~\cite{rsv}: after guessing the intersection with a known feedback
vertex set of size \(k+1\), the task reduces to \emph{disjoint compression}, where we
are given a digraph \(G\), a set \(W\) of at most \(k+1\) vertices with \(G-W\)
acyclic, and an integer \(b\le k\), and must find a set \(X\subseteq V(G)\setminus W\)
of size at most \(b\) such that \(G-X\) is acyclic~\cite{chen}. Call the vertices of
\(W\) \emph{terminals}. Deleting a solution \(X\) leaves all terminals in a directed
acyclic graph; if we knew their relative order in a topological ordering of \(G-X\), we
could separate them in \(2^{O(k)}n^{O(1)}\) time~\cite{chen}. Lokshtanov, Ramanujan,
and Saurabh~\cite{lrs} (preliminary version in SODA~2018) reduced the dependence on the
input size to linear, obtaining \(O(4^k k!\,k^5(n+m))\) time via a recursive
compression theorem. Xiong and Xiao~\cite{xx} observed that separating the last
terminal in a topological ordering requires no knowledge of the order among the other
terminals; interleaving the choice of the last terminal with important separators
yielded an \(O(k!\,2^{o(k)}(n+m))\)-time algorithm. All of these algorithms incur a
\(k!\) factor for the ordering of the terminals. Lokshtanov, Saurabh, and
Xue~\cite{planar}, who gave single-exponential algorithms on planar digraphs, asked
whether \(2^{o(k\log k)}n^{O(1)}\) time is achievable on general digraphs. We answer
this with an iterated-logarithm exponent.

\begin{theorem}\label{thm:main}
Given a digraph with \(n\) vertices and \(m\) arcs and an integer \(k\), one can
deterministically find a feedback vertex set of size at most \(k\), or report that none
exists, in \(2^{O(k\ls k)}\lin\) time.
\end{theorem}

\begin{theorem}\label{thm:sharp}
The algorithm of Theorem~\ref{thm:main} runs in \(\cost\lin\) time.
\end{theorem}

Here \(\ls k\) is the iterated binary logarithm (defined in Section~\ref{sec:prelim};
for instance, \(\ls k\le 5\) for all \(k\le 2^{65536}\)). Theorem~\ref{thm:main} is
proved in Sections~\ref{sec:layers}--\ref{sec:full}, while Theorem~\ref{thm:sharp} is
proved in Appendix~\ref{app:count} by sharpening the counting bound used in the
running-time analysis. The same bounds hold for \dfas{} (Corollary~\ref{cor:arcs}).
Under the Exponential Time Hypothesis, DFVS cannot be solved in \(2^{o(k)}n^{O(1)}\)
time (by replacing each edge of an instance of \textsc{Vertex Cover} with a directed
\(2\)-cycle; see, e.g.,~\cite{cygan,lrs}), while whether \(2^{O(k)}n^{O(1)}\) time is
achievable on general digraphs remains open~\cite{cygan}.

\paragraph{Technical overview.}
Once the relative order of the terminals in disjoint compression is known, the
remaining separation problem can be solved in single-exponential time~\cite{chen}; the
difficulty is finding that order without trying factorially many permutations. We
replace an arbitrary topological order with a decomposition into depth layers whose
membership can be recovered through reachability.

\emph{Depth layers of an extremal solution (Section~\ref{sec:layers}).}
Define the \emph{depth} of a terminal \(v\) in \(G-X\) as the maximum number of
terminals on a directed path ending at \(v\), and group terminals of equal depth into
layers. Unlike an arbitrary topological order, this decomposition guarantees that every
terminal in a deeper layer is reachable from some terminal in each shallower layer. We
need this property to survive the separator exchanges performed by the algorithm, so we
fix an extremal solution \(X_*\) minimizing the sum of terminal depths over \(W\): any
solution respecting the resulting layer order cannot increase any terminal's depth, and
minimality prevents any decrease (Lemma~\ref{lem:rigid}). Adapting the last-terminal
exchange of Xiong and Xiao~\cite{xx} to whole layers (via the pushing argument
of~\cite{chm,cchm}) lets us process the layers one by one in decreasing depth order
while preserving this structure (Lemma~\ref{lem:sweep}).

\emph{Local recovery and candidate families (Section~\ref{sec:local}).}
Consider an interval of layers after all deeper layers have been processed. Its
shallowest layer---its \emph{starting layer}---reaches exactly the terminals of the
interval among the terminals active at entry to the interval once the deletions for
that interval are made, and the same holds inside any subset \(P\subseteq W\)
(Lemma~\ref{lem:local}). Although we do not know which vertices will be deleted,
attaching a private deletable gate from each active vertex of \(P\) to a sink turns the
desired \(s\)-element set into a separator of size at most \(d+s\). Dominating it by an
important separator preserves reachability to those \(s\) vertices while keeping at
most \(d+s\) active vertices of \(P\) reachable, so Lemma~\ref{lem:list}
deterministically enumerates at most \(8^{d+s}\) candidates (where \(d\) is the number
of deletions made while processing the interval), independently of \(|W|\).

\emph{Nested-interval recursion (Sections~\ref{sec:sharp} and~\ref{sec:full}).}
Recovering all terminals of an interval still leaves assigning them to individual
layers, which can require factorially many choices when the layers are small. The key
observation is that to apply Lemmas~\ref{lem:local} and~\ref{lem:list} again on a
smaller subinterval, we need only its starting layer. We therefore first guess the
sizes of all layers and their separators without guessing their vertices (at a cost of
\(2^{O(|W|+b)}\)), partition the layer indices into a nested hierarchy of intervals of
rapidly growing maximum lengths (at most \(\ls|W|\) recursion levels), and recover only
the starting layers of the child intervals before recursing. To recover just those
terminals via Lemma~\ref{lem:local}, we also guess their union at each level without
assigning them to intervals or layers; since layer sizes may vary, we choose a common
boundary offset by averaging so that guessing these unions and assigning their
terminals to layers costs \(2^{O(|W|)}\) across all levels.

At each level, the deletions of its disjoint intervals sum to at most \(b\), giving a
deletion-dependent factor of at most \(8^b=2^{3b}\) per level in the candidate-family
guesses, while the terminal-dependent factors multiply to \(2^{O(|W|)}\) overall.
Together with the remaining costs, this gives \(2^{3b\ls|W|+O(|W|+b)}\lin\) time
(Proposition~\ref{prop:sharp}), and lifting via the recursive compression theorem
of~\cite{lrs} in Section~\ref{sec:full} proves Theorem~\ref{thm:main}.

\emph{Sharpening the exponent (Appendix~\ref{app:count}).}
Via randomized cut expansion---used only as a counting tool---Appendix~\ref{app:count}
improves the size bound on the same candidate families to
\(2^{d+O(s\log(2(d+s)/s))}\) for \(s\ge 1\) (Theorem~\ref{thm:trace}), reducing the
leading deletion-dependent factor from \(8^d\) to \(2^d\). Substituting this count into
the analysis of the same deterministic algorithm proves Theorem~\ref{thm:sharp}.

\paragraph{Related work.}
Beyond parameterized complexity, DFVS has an \(O(\log n\log\log n)\)
approximation~\cite{seymour,enss} and a \(1.9977^n n^{O(1)}\)-time exact
algorithm~\cite{razgon}. Weighted DFVS was recently shown to be fixed-parameter
tractable via directed flow-augmentation by Kim, Kratsch, Pilipczuk, and
Wahlstr{\"o}m~\cite{kkpw}. Parameterized by treewidth \(t\), Bonamy et
al.~\cite{bonamy} gave a \(2^{O(t\log t)}n^{O(1)}\)-time algorithm on general digraphs
with a matching lower bound under the Exponential Time Hypothesis, and a
\(2^{O(t)}n^{O(1)}\)-time algorithm on planar digraphs. Whether DFVS has a polynomial
kernel was also a longstanding open problem~\cite{cygan}, recently resolved in the
negative by Koana and Kumabe~\cite{koana} and Kundu et al.~\cite{kundu} (assuming
\(\mathsf{NP}\not\subseteq\mathsf{coNP}/\mathsf{poly}\)).

Our algorithm builds on important separators, introduced by Marx~\cite{marx}, bounded
in number by \(4^p\) in undirected graphs by Chen, Liu, and Lu~\cite{cll} (see
also~\cite{cygan}), and extended to directed graphs by Chitnis, Hajiaghayi, and
Marx~\cite{chm} and Chitnis et al.~\cite{cchm}. The candidate-family bound in
Lemma~\ref{lem:list} and the counting bound in Theorem~\ref{thm:trace}
(Appendix~\ref{app:count}) are related to
the terminal-reachability families of Anand, Lee, Li, and Saranurak~\cite{anand} and to
the fault-tolerant single-source reachability subgraphs of Baswana, Choudhary, and
Roditty~\cite{bcr} (see also Lokshtanov, Misra, Saurabh, and Zehavi~\cite{lmsz}, who
construct such subgraphs via important separators); our counting proof builds on
farthest minimum-cut expansion~\cite{bcr} (see also~\cite{chen,klmpw} for related
cut-growth arguments in directed cut problems).

\section{Preliminaries}\label{sec:prelim}

Write \(D=(V,E)\), \(n=|V|\), and \(m=|E|\). All paths and cycles are directed. For
\(X\subseteq V\), the graph \(D-X\) is the subgraph induced by \(V\setminus X\); for
\(S\subseteq V\), \(\reach_D(S)\) denotes the set of vertices reachable from \(S\) in
\(D\) (including \(S\) itself). All logarithms are base two. Define the tower sequence \(\tau_0=1\),
\(\tau_{i+1}=2^{\tau_i}\) (so \(\tau_1=2\), \(\tau_2=4\), \(\tau_3=16\),
\(\tau_4=65536\), and \(\tau_5=2^{65536}\)), and put
\[
  \ls x=\min\{i\ge 0: x\le \tau_i\}\qquad\text{for }x\ge 0.
\]
Note that \(\tau_i\ge 2^i\) for every \(i\ge 0\) (so \(\sum_{i\ge 0}1/\tau_i\le 2\)),
and \(\ls(k+1)\le \ls k+1\).

Any vertex with a self-loop must belong to every feedback vertex set, so we first
delete all such vertices and decrease \(k\) accordingly, rejecting if \(k\) becomes
negative. We also remove parallel arcs in linear time by deduplicating the
out-neighbors of each vertex.

\paragraph{Disjoint compression.}
Given a feedback vertex set \(W_0\) of size at most \(k+1\), we guess its intersection
\(I\) with a desired solution by trying all subsets \(I\subseteq W_0\) with
\(|I|\le k\). In \(G=D-I\), the remaining set \(W=W_0\setminus I\) still meets every
cycle (so \(G-W\) is acyclic). The \emph{disjoint compression} problem asks for a set
\(X\subseteq V(G)\setminus W\) of size at most \(b=k-|I|\) such that \(G-X\) is
acyclic. We call \((G,W,b)\) an \emph{instance} and such a set \(X\) a \emph{solution}.
The vertices of \(W\) are \emph{protected} (undeletable) terminals, and we write
\(h=|W|\). If \(W=\varnothing\), then \(G\) is already acyclic and \(\varnothing\) is a
solution, so we assume \(h\ge 1\).

For linear dependence on \(n+m\), we use the recursive compression theorem of
Lokshtanov, Ramanujan, and Saurabh~\cite{lrs}, specialized to DFVS.

\begin{theorem}[{\cite{lrs}}]\label{thm:lrs}
Let \(\Psi\) be a function satisfying \(\Psi(k)\ge k\) and \(\Psi(k)\ge 2\Psi(k-1)\)
for all \(k\ge 1\). Suppose there is a deterministic algorithm that, given a digraph
\(D\) on \(n\) vertices and \(m\) arcs, an integer \(k\), and a feedback vertex set
\(W_0\) of \(D\) of arbitrary size, returns a minimum feedback vertex set of \(D\) if
its size is at most \(k\) (and reports none otherwise) in \(O(\Psi(k)|W_0|(n+m))\) time
for nonempty \(W_0\) and \(O(n+m)\) time for \(W_0=\varnothing\). Then DFVS can be
solved deterministically in \(O(k\Psi(k)(n+m))\) time.
\end{theorem}

\paragraph{Important separators.}
Let \(K\) be a digraph with distinct vertices \(x,y\) and a set of protected vertices
containing \(x\) and \(y\). For a set \(Q\) of unprotected vertices, put
\(R(Q)=\reach_{K-Q}(\{x\})\); we call \(Q\) an \emph{\(x\)--\(y\) separator} if
\(y\notin R(Q)\). An \(x\)--\(y\) separator \(Z\) is \emph{important} if it is
inclusion-minimal and there is no \(x\)--\(y\) separator \(Z'\) with \(|Z'|\le |Z|\)
and \(R(Z)\subsetneq R(Z')\). We say that an \(x\)--\(y\) separator \(Z\)
\emph{dominates} \(Q\) if
\[
  |Z|\le |Q| \quad\text{and}\quad R(Q)\subseteq R(Z).
\]
Important separators were introduced by Marx~\cite{marx}; the directed enumeration
bound below is due to Chitnis, Hajiaghayi, and Marx~\cite{chm} and, in the form
allowing protected vertices, Chitnis et al.~\cite{cchm}.

\begin{proposition}[{\cite{marx,chm,cchm}}]\label{prop:imp-sep}
Let \(K\) be a digraph with distinct vertices \(x,y\) and a set of protected vertices
containing \(x\) and \(y\). Every \(x\)--\(y\) separator \(Q\) in \(K\) is dominated by
an important \(x\)--\(y\) separator. Moreover, for every integer \(p\ge 0\), there are
at most \(4^p\) important \(x\)--\(y\) separators of size at most \(p\), and they can be
enumerated deterministically in \(2^{O(p)}(|V(K)|+|E(K)|)\) time.
\end{proposition}

\section{Depth layers and layer-by-layer separation}\label{sec:layers}

Fix an instance \((G,W,b)\) of disjoint compression that has a solution, with
\(h=|W|\ge 1\). Rather than fixing a total order of the terminals, we partition \(W\)
into depth layers and show that the layers can be separated one at a time by important
separators.

\subsection{Choosing the depth layers}\label{sec:depth}

For a solution \(X\) and terminals \(u,v\in W\), write \(u\prec_X v\) if there is a
directed path of positive length from \(u\) to \(v\) in \(G-X\). Since \(G-X\) is
acyclic, \(\prec_X\) is a strict partial order on \(W\). Define the \emph{depth} of
\(v\in W\) in \(G-X\) by
\[
  \dep_X(v)=1+\max\{\dep_X(u):u\in W,\ u\prec_X v\},\qquad \max\varnothing=0,
\]
which counts the maximum number of terminals on a directed path in \(G-X\) ending at
\(v\). To preserve the depth layers under subsequent separator exchanges, fix an
extremal solution \(X_*\) minimizing \(\sum_{v\in W}\dep_X(v)\) over all solutions
\(X\), and set
\[
  \rho(v)=\dep_{X_*}(v),\qquad H=\max_{v\in W}\rho(v),\qquad
  L_i=\{v\in W:\rho(v)=i\}\quad(1\le i\le H).
\]
Every layer \(L_i\) is nonempty, since a longest chain ending at a vertex of depth
\(H\) hits every depth \(1,\ldots,H\). This choice is only for the analysis; the
algorithm guesses the needed data. Call a solution \(Y\) \emph{compatible} with
\(\rho\) (or simply \emph{compatible}) if \(u\prec_Y v\) implies \(\rho(u)<\rho(v)\)
for all \(u,v\in W\); in particular, no two terminals in the same layer reach one
another in \(G-Y\).

\begin{lemma}\label{lem:rigid}
Every compatible solution \(Y\) satisfies \(\dep_Y(v)=\rho(v)\) for every \(v\in W\).
In particular, for \(1\le i\le j\le H\), every terminal in \(L_j\) belongs to
\(\reach_{G-Y}(L_i)\).
\end{lemma}

\begin{proof}
Because \(Y\) is compatible, any chain \(v_1\prec_Y\cdots\prec_Y v_t=v\) in \(W\) has
strictly increasing positive integer depths \(1\le\rho(v_1)<\cdots<\rho(v_t)=\rho(v)\),
so \(t\le\rho(v)\) and hence \(\dep_Y(v)\le\rho(v)\). A strict inequality for any
\(v\in W\) would give \(\sum_{u\in W}\dep_Y(u)<\sum_{u\in W}\rho(u)\), contradicting
the choice of \(X_*\). Thus \(\dep_Y(v)=\rho(v)\) for all \(v\in W\). Taking a chain of
length \(j\) in \(G-Y\) ending at a given \(v\in L_j\), the depths along the chain must
be \(1,\ldots,j\) in order, so its \(i\)-th vertex lies in \(L_i\) and reaches \(v\) in
\(G-Y\) (via a path of length zero when \(i=j\)).
\end{proof}

The second claim concerns \(L_i\) collectively: a single terminal of \(L_i\) need not
reach every deeper terminal. Figure~\ref{fig:instance} gives a running instance on
\(12\) terminals together with its extremal depth layers; in \(G-X_*\), terminal
\(2\in L_4\) reaches \(9\) and \(12\) but none of \(8\), \(5\), and \(10\), which are
reached from the other terminal \(4\in L_4\).

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1.66cm,y=1.12cm]
  % one column per layer; the last column is shifted to make room for alpha, beta, gamma
  \foreach \i/\X in {1/1,2/2,3/3,4/4,5/5,6/6,7/7,8/8.9} {
    \fill[black!5,rounded corners=3pt] (\X-.25,-1.48) rectangle (\X+.25,1.48);
    \node[tag] at (\X,1.83) {\(L_{\i}\)};
  }
  \foreach \t/\X/\Y in {6/1/1,11/1/-1,1/2/1,3/2/-1,7/3/0,2/4/1,4/4/-1,8/5/0,
                         5/6/0,9/7/1,10/7/-1,12/8.9/1}
    \node[terminal] (n\t) at (\X,\Y) {\(\t\)};
  \node[ordinary,cut] (delta) at (2,2.5) {\(\delta\)};
  \node[ordinary,cut] (eps) at (2.5,-2.2) {\(\varepsilon\)};
  \node[ordinary,cut] (zeta) at (6,-2.2) {\(\zeta\)};
  \node[ordinary,cut] (alpha) at (8.26,.5) {\(\alpha\)};
  \node[ordinary] (beta) at (8.26,-.6) {\(\beta\)};
  \node[ordinary] (gamma) at (7.58,-.02) {\(\gamma\)};
  \foreach \u/\v in {6/1,6/3,11/3,1/7,3/7,3/4,7/2,7/4,7/8,4/8,8/5,5/9,5/10,2/9,9/12}
    \draw[arc] (n\u) -- (n\v);
  \draw[arc] (n8) to[bend right=24] (n10);
  \draw[arc] (beta) -- (gamma);
  \draw[arc] (gamma) -- (n9);
  \draw[arc] (beta) -- (n10);
  \foreach \u/\v in {n7/delta,delta/n6,n4/eps,eps/n11,zeta/n4,n9/alpha,alpha/beta}
    \draw[broken] (\u) -- (\v);
  \draw[broken] (n12) .. controls (9.5,.35) and (9.45,-2.2) .. (8.4,-2.2) -- (zeta);
\end{tikzpicture}
\caption{The running example. The instance has the terminals \(W=\{1,\ldots,12\}\)
(circles), six unprotected vertices (squares), and \(b=4\). Each of the cycles
\(6\to 1\to 7\to\delta\to 6\), \(11\to 3\to 4\to\varepsilon\to 11\), and
\(4\to 8\to 5\to 9\to 12\to\zeta\to 4\) has a single unprotected vertex, so
\(\delta,\varepsilon,\zeta\) belong to every solution, and the fourth deleted vertex
must lie on the cycle \(9\to\alpha\to\beta\to\gamma\to 9\). Deleting \(\alpha\) or
\(\beta\) gives every terminal the same depth, and both choices minimize the sum of the
depths. Deleting \(\gamma\) keeps the path \(9\to\alpha\to\beta\to 10\), which raises
the depth of \(10\) from \(7\) to \(8\). The drawing shows
\(X_*=\{\alpha,\delta,\varepsilon,\zeta\}\) (filled squares; arcs at deleted vertices
are dashed) with each layer \(L_1,\ldots,L_8\) of \(X_*\) in its own column.}
\label{fig:instance}
\end{figure}

\subsection{Processing a whole layer with one separator}\label{sec:sweep}

We process the layers \(L_H,\ldots,L_1\) in decreasing order of depth, maintaining a
set \(C\subseteq V(G)\setminus W\) of deleted vertices and a set \(U\subseteq W\) of
active terminals, initially \(C=\varnothing\) and \(U=W\). Processed terminals remain
in \(K=G-C\). Just before layer \(L_i\) is processed, \(U=\bigcup_{j\le i}L_j\) and the
following invariant holds:
\begin{equation*}\tag{\(\star\)}\label{eq:inv}
  \text{for every \(j>i\), \(K\) has no positive-length walk from \(L_j\) to
  \(\bigcup_{\ell\le j}L_\ell\).}
\end{equation*}
By~\eqref{eq:inv}, no cycle of \(K\) contains a terminal outside \(U\); since \(G-W\)
is acyclic, every cycle of \(K\) meets \(U\).

To process \(L_i\subseteq U\) in \(K=G-C\), first check that \(K\) has no arc with both
endpoints in \(L_i\) (if such an arc exists, no compatible solution contains \(C\)).
Starting from \(K-L_i\), build an auxiliary digraph \(K_{L_i}\) by adding a new source
\(x\) with arcs to all out-neighbors of \(L_i\) outside \(L_i\) in \(K\), and a new
sink \(y\) with arcs into it from all in-neighbors of \(L_i\) outside \(L_i\) in \(K\)
and from every vertex of \(U\setminus L_i\); keep \(x\), \(y\), and \(W\setminus L_i\)
protected. An \(x\)--\(y\) separator \(Z\) in \(K_{L_i}\) hits every positive-length
walk from \(L_i\) to \(U\) in \(K\): following any such walk to its first subsequent
visit to \(U\) gives an \(x\)--\(y\) path in \(K_{L_i}\) (ending at \(y\) directly if
that visit lies in \(U\setminus L_i\), or via the arc from its predecessor into \(y\)
if it returns to \(L_i\)). Conversely, any \(x\)--\(y\) path in \(K_{L_i}\) restores a
positive-length walk from \(L_i\) to \(U\) in \(K\). Adding \(Z\) to \(C\) and removing
\(L_i\) from \(U\) therefore preserves~\eqref{eq:inv}.

Separating sequences of terminal sets also appears in the skew-separator framework of
Chen et al.~\cite{chen}. The following lemma adapts the last-terminal exchange of Xiong
and Xiao~\cite{xx} to whole depth layers in disjoint compression, using the standard
important-separator pushing argument (see also~\cite{cchm}).

\begin{lemma}[Adapted from~\cite{xx}]\label{lem:sweep}
Just before processing \(L_i\), if a compatible solution \(Y\) contains \(C\), then
there exist an important \(x\)--\(y\) separator \(Z\) in \(K_{L_i}\) and a compatible
solution \(Y'\) with \(C\cup Z\subseteq Y'\) and \(|Y'|\le |Y|\).
\end{lemma}

\begin{proof}
Acyclicity and compatibility of \(Y\) forbid any positive-length walk from \(L_i\) to
\(U\) in \(G-Y\), so \(S=Y\setminus C\) is an \(x\)--\(y\) separator in \(K_{L_i}\).
Set \(R=\reach_{K_{L_i}-S}(\{x\})\) and let \(S_0\) consist of the vertices outside
\(R\) with an in-neighbor in \(R\). Then \(S_0\subseteq S\) and \(R(S_0)=R\), so
\(S_0\) is also an \(x\)--\(y\) separator in \(K_{L_i}\). By
Proposition~\ref{prop:imp-sep}, choose an important \(x\)--\(y\) separator \(Z\)
dominating \(S_0\) and set \(Y'=(Y\setminus S_0)\cup Z\). Clearly \(C\cup Z\subseteq Y'\)
and \(|Y'|\le |Y|\).

Every restored vertex \(u\in S_0\setminus Z\) has an in-neighbor in \(R\) and is
therefore reachable from \(x\) in \(K_{L_i}-Z\). If \(u\) could reach \(U\) in \(K-Z\),
following such a path to its first vertex in \(U\) would reach \(y\) in \(K_{L_i}-Z\),
contradicting that \(Z\) separates \(x\) from \(y\). Hence no walk in \(G-Y'\) ending
in \(U\) passes through a restored vertex, so every such walk already exists in
\(G-Y\). Because every cycle in \(K\) meets \(U\), it follows that \(G-Y'\) is acyclic.
Now let \(u\prec_{Y'}v\). If \(v\in U\), then \(u\prec_Y v\) and thus
\(\rho(u)<\rho(v)\). If \(v\notin U\), then \(v\in L_j\) for some \(j>i\), and
by~\eqref{eq:inv} no terminal in \(L_j\) or a deeper layer has a positive-length walk
to \(v\) in \(K\); hence again \(\rho(u)<\rho(v)\). Thus \(Y'\) is compatible.
\end{proof}

Applying Lemma~\ref{lem:sweep} iteratively from \(Y=X_*\) and \(C=\varnothing\) across
\(L_H,\ldots,L_1\) produces pairwise disjoint important separators \(Z_H,\ldots,Z_1\)
(since previously deleted vertices are absent from \(K\)). Their union
\(C_*=\bigcup_{i=1}^H Z_i\) satisfies \(|C_*|\le |X_*|\le b\); at the end
\(U=\varnothing\) and~\eqref{eq:inv} holds for all \(j\ge 1\) in \(G-C_*\), so
\(G-C_*\) is acyclic and \(C_*\) is compatible. In the running example, this produces
\(Z_8=\{\zeta\}\), \(Z_7=\{\beta\}\), \(Z_4=\{\varepsilon\}\), \(Z_3=\{\delta\}\),
and \(Z_i=\varnothing\) otherwise; Figure~\ref{fig:exchange} illustrates the exchange
at \(i=7\).

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
 \foreach \dx/\case in {0/0,8.25/1} {
   \begin{scope}[xshift=\dx cm]
     \ifnum\case=0
       \tikzset{va/.style=cut,vb/.style={},toA/.style=broken,toB/.style=broken,
         fromB/.style={arc,faint}}
     \else
       \tikzset{va/.style=live,vb/.style=cut,toA/.style=patharc,toB/.style=broken,
         fromB/.style=broken}
     \fi
     \node[terminal,live] (x) at (0,0) {\(x\)};
     \node[terminal,live] (t) at (1.45,1.24) {\(12\)};
     \node[ordinary,va] (a) at (1.45,0) {\(\alpha\)};
     \node[ordinary,vb] (b) at (3.06,0) {\(\beta\)};
     \node[ordinary] (c) at (4.65,1.24) {\(\gamma\)};
     \node[terminal] (y) at (6.25,0) {\(y\)};
     \draw[patharc] (x) -- (t);
     \draw[toA] (x) -- (a);
     \draw[toB] (a) -- (b);
     \draw[fromB] (b) -- (c);
     \draw[fromB] (b) -- (y);
     \draw[arc,faint] (c) -- (y);
     \ifnum\case=0
       \node[tag] at (3.14,-.95) {\(S_0=\{\alpha\},\quad R=\{x,12\}\)};
     \else
       \node[tag] at (3.14,-.95) {\(Z_7=\{\beta\},\quad R(Z_7)=\{x,12,\alpha\}\)};
     \fi
   \end{scope}
 }
\end{tikzpicture}
\caption{Lemma~\ref{lem:sweep} in the running example for \(i=7\), where
\(L_7=\{9,10\}\). Layer \(L_8=\{12\}\) has been processed with \(Z_8=\{\zeta\}\), so
\(C=\{\zeta\}\). Only the part of \(K_{L_7}\) that is reachable from \(x\) is drawn;
the arcs \(\beta\to y\) and \(\gamma\to y\) come from the arcs \(\beta\to 10\) and
\(\gamma\to 9\) of \(G\). Left: for \(Y=X_*\) the proof finds \(S_0=\{\alpha\}\) and
\(R=\{x,12\}\). Right: the important separator \(Z_7=\{\beta\}\) dominates \(S_0\),
and the new solution is \(Y'=\{\beta,\delta,\varepsilon,\zeta\}\).}
\label{fig:exchange}
\end{figure}

\section{Recovering an interval from its own deletions}\label{sec:local}

Section~\ref{sec:layers} shows how to process the layers once they are known, whereas
the algorithm does not know the layers in advance. For an interval of layer indices
\(J=[a,c]\subseteq[1,H]\), write
\[
  W_J=\bigcup_{i\in J}L_i,\qquad
  C_{>c}=\bigcup_{i>c}Z_i,\qquad
  Z_J=\bigcup_{i\in J}Z_i,\qquad
  U_c=\bigcup_{i\le c}L_i;
\]
see Figure~\ref{fig:interval}. The next lemma shows that once all layers deeper than \(c\) have been processed, the
terminals of \(J\) inside any subset \(P\subseteq W\) are determined by \(L_a\)
and the deletions \(Z_J\) made inside \(J\) alone.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=.92cm,y=.85cm]
  % Left row labels
  \node[anchor=east,ink,font=\small] at (.35,0) {layers};
  \node[anchor=east,rust,font=\small] at (.35,-1.05) {deletions};

  % Region 1: 1 .. a-1 (active, before J)
  \node[block,minimum width=.84cm,minimum height=.58cm,font=\small] at (1.0,0) {\(L_1\)};
  \node[slate,font=\small] at (1.9,0) {\(\cdots\)};
  \node[block,minimum width=.84cm,minimum height=.58cm,font=\small] at (2.8,0) {\(L_{a-1}\)};

  % Region 2: a .. c (interval J, highlighted)
  \draw[selected] (3.55,-.42) rectangle (6.65,.42);
  \node[live,rounded corners=2pt,minimum width=.84cm,minimum height=.58cm,font=\small] at (4.15,0) {\(L_a\)};
  \node[ink,font=\small] at (5.1,0) {\(\cdots\)};
  \node[selected,fill=white,minimum width=.84cm,minimum height=.58cm,font=\small] at (6.05,0) {\(L_c\)};

  % Region 3: c+1 .. H (already processed)
  \node[retired,minimum width=.88cm,minimum height=.58cm,font=\small] at (7.5,0) {\(L_{c+1}\)};
  \node[black!45,font=\small] at (8.45,0) {\(\cdots\)};
  \node[retired,minimum width=.84cm,minimum height=.58cm,font=\small] at (9.35,0) {\(L_H\)};

  % Overbraces for W_J, processed, and U_c
  \draw[ink,line width=.7pt,decorate,decoration={brace,amplitude=4pt}]
    (3.55,.55) -- (6.65,.55) node[midway,above=4pt,font=\small,ink] {\(W_J\)};
  \node[font=\scriptsize,black!55] at (8.42,.80) {processed};
  \draw[slate,line width=.7pt,decorate,decoration={brace,amplitude=5pt}]
    (.58,1.35) -- (6.65,1.35) node[midway,above=5pt,font=\small,slate] {\(U_c\) (active)};

  % Separate row for vertex deletions (Z_J and C_{>c})
  \draw[rust,fill=rust!8,rounded corners=2pt,line width=.75pt]
    (3.55,-1.35) rectangle (6.65,-.75)
    node[midway,font=\small,rust] {\(Z_J\)};
  \draw[rust!70,fill=rust!14,rounded corners=2pt,line width=.65pt]
    (7.05,-1.35) rectangle (9.80,-.75)
    node[midway,font=\small,rust!85] {\(C_{>c}\)};
\end{tikzpicture}
\caption{Notation for an interval \(J=[a,c]\). At entry to \(J\), the layers deeper
than \(c\) have been processed using the deletions \(C_{>c}\), leaving \(U_c\) active;
processing \(J\) uses the deletions \(Z_J\).}
\label{fig:interval}
\end{figure}

\begin{lemma}\label{lem:local}
For every interval \(J=[a,c]\subseteq[1,H]\) and every subset \(P\subseteq W\),
\[
  \reach_{G-(C_{>c}\cup Z_J)}(L_a)\cap U_c\cap P=W_J\cap P.
\]
\end{lemma}

\begin{proof}
Since \(C_*\) is compatible, Lemma~\ref{lem:rigid} gives a path in \(G-C_*\) from
\(L_a\) to every vertex of \(\bigcup_{j\ge a}L_j\). Because \(C_{>a-1}\subseteq C_*\),
every such vertex remains reachable from \(L_a\) in \(G-C_{>a-1}\). Conversely,
by~\eqref{eq:inv} immediately after \(L_a\) is processed, the graph \(G-C_{>a-1}\) has
no positive-length walk from \(L_a\) to \(\bigcup_{\ell\le a}L_\ell\); hence no
shallower terminal (in \(\bigcup_{\ell<a}L_\ell\)) is reachable from \(L_a\). Thus
\[
  \reach_{G-C_{>a-1}}(L_a)\cap W=\bigcup_{j\ge a}L_j.
\]
Since \(C_{>a-1}=C_{>c}\cup Z_J\) and \(U_c=\bigcup_{j\le c}L_j\), intersecting both
sides with \(U_c\cap P\) gives the claimed equality.
\end{proof}

Allowing an arbitrary subset \(P\subseteq W\) will let Section~\ref{sec:sharp} recover
only the sparse subsets of terminals needed at the next recursion level.

To identify \(W_J\cap P\) without knowing \(Z_J\), we construct a deterministic family
of candidate subsets parameterized by the subset size \(s=|W_J\cap P|\) and the number
\(d=|Z_J|\) of vertices deleted while processing \(J\). Anand, Lee, Li, and Saranurak~\cite[Definition~26 and Theorem~27]{anand}
bound single-source terminal-reachability families in terms of the total number of
terminals; our construction below is instead parameterized by \(d\) and \(s\).

\begin{lemma}\label{lem:list}
Given a digraph \(K\) on at most \(n\) vertices and \(m\) arcs with a set of protected
vertices containing \(S\cup T\) (where \(S,T\subseteq V(K)\) may overlap), and integers
\(d,s\ge 0\), one can deterministically construct in \(2^{O(d+s)}\lin\) time a family
\(\listB(K,S,T,s,d)\) of at most \(8^{d+s}\) \(s\)-element subsets of \(T\) containing
every set \(\reach_{K-Z}(S)\cap T\) of size \(s\) with \(Z\subseteq V(K)\)
unprotected and \(|Z|\le d\).
\end{lemma}

\begin{proof}
If \(s=0\), return \(\{\varnothing\}\). Otherwise build an auxiliary digraph \(K'\)
from \(K\) by adding a protected source \(x\) with arcs to all of \(S\), a protected
sink \(y\), and for each \(t\in T\) a new unprotected gate vertex \(g_t\) with arcs
\(t\to g_t\to y\), keeping all existing protections. Suppose
\(B=\reach_{K-Z}(S)\cap T\) has size \(s\) for an unprotected set \(Z\) with
\(|Z|\le d\). Then
\[
  Q=Z\cup\{g_t:t\in B\}
\]
is an \(x\)--\(y\) separator in \(K'\) of size at most \(p=d+s\). By
Proposition~\ref{prop:imp-sep}, let \(Q^*\) be an important \(x\)--\(y\) separator in
\(K'\) dominating \(Q\). Because \(Q\) removes no vertex of \(K-Z\), every vertex of
\(B\) is reachable from \(x\) in \(K'-Q\) and hence also in \(K'-Q^*\). Conversely,
for every \(t\in\reach_{K'-Q^*}(\{x\})\cap T\), the path \(t\to g_t\to y\) forces
\(g_t\in Q^*\), so at most \(|Q^*|\le p\) vertices of \(T\) are reachable from \(x\) in
\(K'-Q^*\).

Define
\[
  \listB(K,S,T,s,d)=\bigcup_{Q^*}\binom{\reach_{K'-Q^*}(\{x\})\cap T}{s},
\]
where \(Q^*\) ranges over all important \(x\)--\(y\) separators of size at most \(p\)
in \(K'\). Domination ensures that \(B\in\listB(K,S,T,s,d)\). By
Proposition~\ref{prop:imp-sep}, there are at most \(4^p\) such separators and at most
\(\binom{p}{s}\le 2^p\) subsets per separator, giving
\(|\listB(K,S,T,s,d)|\le 4^p 2^p=8^{d+s}\). Since \(K'\) has \(O(n)\) vertices and
\(O(n+m)\) arcs, enumerating the separators, generating the corresponding
\(s\)-subsets, and removing duplicates by sorting in fixed terminal order takes
\(2^{O(d+s)}\lin\) time.
\end{proof}

At entry to an interval \(J=[a,c]\) after all deeper layers have been processed,
knowing \(L_a\), \(U\), \(s=|W_J\cap P|\), and \(d=|Z_J|\) lets the algorithm branch
over the candidates in \(\listB(G-C,L_a,U\cap P,s,d)\) to find \(W_J\cap P\) without
knowing which vertices belong to \(Z_J\) in advance. Figure~\ref{fig:gates} illustrates
Lemmas~\ref{lem:local} and~\ref{lem:list} on the running instance.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=.94cm]
 \foreach \dx/\k in {0/0,8.4/1} {
   \begin{scope}[xshift=\dx cm]
     \ifnum\k=0
       \tikzset{blocker/.style=cut,extra/.style=faint,gfour/.style=faint,
         next/.style=broken}
     \else
       \tikzset{blocker/.style=live,extra/.style=live,gfour/.style=cut,
         next/.style=patharc}
     \fi
     \node[terminal,faint] (y) at (3.14,2.58) {\(y\)};
     \foreach \t/\pos in {10/0,5/1.41,9/2.81,12/4.21}{
       \node[terminal,live] (t\t) at (\pos,0) {\(\t\)};
       \node[ordinary,cut] (g\t) at (\pos,1.21) {\(g_{\t}\)};
     }
     \node[terminal,extra] (t4) at (6.35,0) {\(4\)};
     \node[ordinary,gfour] (g4) at (6.35,1.21) {\(g_4\)};
     \node[ordinary,blocker] (z) at (5.28,0) {\(\zeta\)};
     \node[terminal,live] (x) at (1.41,-.98) {\(x\)};
     \node[ordinary,live] (a) at (2.81,-1.87) {\(\alpha\)};
     \node[ordinary,blocker] (b) at (0,-1.87) {\(\beta\)};
     \draw[patharc] (x) edge (t5) (t5) edge (t10) (t5) edge (t9)
                    (t9) edge (t12) (t9) edge (a);
     \draw[next] (a) edge (b) (b) edge (t10) (t12) edge (z) (z) edge (t4);
     \foreach \t in {10,5,9,12,4}
       \draw[arc,faint] (t\t) edge (g\t) (g\t) edge (y);
     \ifnum\k=0
       \node[tag] at (4.9,-1.45) {\(Q\), of size \(6\)};
     \else
       \node[tag] at (4.9,-1.45) {\(Q^*\), of size \(5\)};
     \fi
   \end{scope}
 }
\end{tikzpicture}
\caption{Lemma~\ref{lem:list} in the running example, with \(K=G\), \(S=L_6=\{5\}\),
\(T=\{4,5,9,10,12\}\), \(s=4\), and \(d=2\). Only the relevant part of \(K'\) is drawn,
and filled squares are deleted. Left: after the deletion of \(Z=\{\beta,\zeta\}\) the
vertices of \(T\) reachable from \(5\) are \(B=\{5,9,10,12\}\), and
\(Q=Z\cup\{g_5,g_9,g_{10},g_{12}\}\) is an \(x\)--\(y\) separator of size \(6\). Right:
the important separator \(Q^*=\{g_4,g_5,g_9,g_{10},g_{12}\}\) dominates \(Q\); the
vertices \(\beta\), \(\zeta\), and \(4\) are now reachable from \(x\). The family
contains the five subsets of \(T\) of size \(4\), and \(B\) is one of them. This is the
situation of Lemma~\ref{lem:local} for \(J=[6,8]\) and \(P=T\), where
\(Z_J=\{\beta,\zeta\}\) and \(W_J\cap P=B\).}
\label{fig:gates}
\end{figure}

\section{Recursive compression via nested intervals}\label{sec:sharp}

Lemmas~\ref{lem:local} and~\ref{lem:list} allow us to enumerate candidates for the
terminals of an interval once its starting layer is known, without knowing its
separators. Assigning all recovered terminals to individual layers at once may still
require factorially many choices. Because processing a smaller subinterval requires
only its own starting layer to apply Lemmas~\ref{lem:local} and~\ref{lem:list} again,
we recursively recover only the starting layers of the subintervals.

\begin{proposition}\label{prop:sharp}
Given an instance \((G,W,b)\) of disjoint compression with \(h=|W|\ge 1\), one can
deterministically find a solution, or report that none exists, in
\(2^{3b\ls h+O(h+b)}\lin\) time.
\end{proposition}

\subsection{Nested intervals and sparse layer subsets}\label{sec:anchors}

Throughout this section, \(i\) denotes a level of the hierarchy and \(j\) denotes a
depth-layer index. First branch over all guesses for the layer sizes
\(w_1,\ldots,w_H\) (a composition \(w_1+\cdots+w_H=h\) of positive integers, which
also determines \(H\); \(2^{h-1}\) choices) and for the separator sizes
\(z_1,\ldots,z_H\) (nonnegative integers with \(\sum_{j=1}^H z_j\le b\);
\(\binom{b+H}{H}\le 2^{h+b}\) choices, giving at most \(2^{2h+b}\) choices in total).
Fixing these two tuples determines \(d_J=\sum_{j\in J}z_j\) for every interval
\(J\subseteq[1,H]\). If \(H=1\), check that \(G\) has no arc with both endpoints in
\(W\), branch over all important \(x\)--\(y\) separators \(Z\) of size \(z_1\) in
\(G_W\) (at most \(4^{z_1}\le 4^b\) choices by Proposition~\ref{prop:imp-sep}), and
return \(Z\) if \(G-Z\) is acyclic (aborting this choice of widths and separator sizes
if none succeeds).

Assume now \(H\ge 2\). Define the maximum interval lengths
\[
  t_i=\tau_i^2\quad(i\ge 0),\qquad \mu=\min\{i\ge 1: t_i\ge H\}.
\]
Because every \(\tau_i\) is a power of two and \(\tau_i\le\tau_{i+1}\), we have
\(t_i\mid t_{i+1}\) for all \(i\ge 0\). Moreover, \(t_i\ge\tau_i\) gives
\(\mu\le\ls H\le\ls h\), while minimality of \(\mu\) gives \(t_{\mu-1}<H\).

Given an offset \(r\in\{0,\ldots,t_{\mu-1}-1\}\) (chosen below), we partition
\([1,H]\) into a nested hierarchy of intervals at levels \(0\le i\le \mu\): the root at
level \(\mu\) is \([1,H]\), and for each \(0\le i<\mu\) the level-\(i\) intervals start
at \(1\) and at every index \(j\in[1,H]\) with \(j\equiv r\pmod{t_i}\), ending just
before the next start or at \(H\). Divisibility \(t_i\mid t_{i+1}\) ensures that every
level-\(i\) interval lies inside a unique level-\((i+1)\) interval, and every
level-\(i\) interval has length at most \(t_i\) (so level~\(0\) consists of singleton
layers \([1,1],\ldots,[H,H]\), and every level-\(i\) interval with start \(a>1\)
satisfies \(a\equiv r\pmod{t_i}\)). Figure~\ref{fig:nested} illustrates this hierarchy.

For each level \(0\le i<\mu\), the starting layers of the level-\(i\) intervals (other
than possibly \(L_1\)) have total size
\[
  a_i=\sum_{\substack{1\le j\le H\\ j\equiv r\bmod t_i}} w_j,
\]
corresponding in the extremal depth decomposition of Section~\ref{sec:layers} to the
terminal set
\[
  A_i=\bigcup\{L_j: 1\le j\le H,\ j\equiv r\pmod{t_i}\}.
\]
Since \(t_0=1\) and \(t_i\mid t_{i+1}\), these sets are nested:
\(W=A_0\supseteq A_1\supseteq\cdots\supseteq A_{\mu-1}\) (and
\(h=a_0\ge a_1\ge\cdots\ge a_{\mu-1}\)). Because layer sizes may vary, we choose the
offset \(r\) by averaging: for \(r\) chosen uniformly in
\(\{0,\ldots,t_{\mu-1}-1\}\), divisibility \(t_i\mid t_{\mu-1}\) ensures that
\(r\bmod t_i\) is uniform, so \(\mathbb{E}[a_i]=h/t_i\) for every \(i<\mu\). Pick the
smallest \(r\in\{0,\ldots,t_{\mu-1}-1\}\) minimizing \(\sum_{i<\mu}\tau_i a_i\); this
is computed deterministically from the widths \(w_1,\ldots,w_H\) in \(t_{\mu-1}<H\)
trials. Since \(\sum_{i\ge 0}1/\tau_i\le 2\), averaging yields
\begin{equation}\label{eq:anchor}
  \sum_{i<\mu}\tau_i a_i
  \le h\sum_{i<\mu}\frac{\tau_i}{t_i}
  = h\sum_{i<\mu}\frac{1}{\tau_i}
  \le 2h.
\end{equation}
Each level-\((i+1)\) interval contains at most \(t_{i+1}/t_i\le 2^{2\tau_i}\) indices
congruent to \(r\) modulo \(t_i\), so assigning each vertex of \(A_i\) to its starting
layer contributes \(O(\tau_i)\) to the exponent. Squaring \(\tau_i\) in
\(t_i=\tau_i^2\) ensures that these costs sum to \(O(h)\) across all levels
by~\eqref{eq:anchor}, whereas taking \(t_i=\tau_i\) would give only an \(O(h\ls H)\)
bound.

To apply Lemmas~\ref{lem:local} and~\ref{lem:list} with \(P=A_i\) so that only the
selected level-\(i\) starting layers are recovered, the algorithm guesses the nested
unions \(W=A_0\supseteq A_1\supseteq\cdots\supseteq A_{\mu-1}\) in advance, without
assigning their terminals to intervals or layers: choosing each \(A_i\subseteq A_{i-1}\)
of size \(a_i\) in turn yields, by \(a_i\le\tau_i a_i\) and~\eqref{eq:anchor}, at most
\begin{equation}\label{eq:nested-sets}
  \prod_{i=1}^{\mu-1}\binom{a_{i-1}}{a_i}
  \le \prod_{i=1}^{\mu-1} 2^{a_{i-1}}
  \le 2^{\sum_{i<\mu}a_i}
  \le 2^{2h}
\end{equation}
choices. The recursion then uses Lemmas~\ref{lem:local} and~\ref{lem:list} to recover
the subset of \(A_i\) belonging to each interval. For example, in
Figure~\ref{fig:nested}, processing \([3,18]\) at level~\(2\) requires only the four
starting layers \(L_3,L_7,L_{11},L_{15}\) for level~\(1\), so we recover only
\(A_1\cap W_{[3,18]}\) and partition it into those four layers before recursing; upon
entering \([15,18]\) at level~\(1\), we then recover \(A_0\cap W_{[15,18]}=W_{[15,18]}\)
from \(L_{15}\) and partition it into \(L_{15},L_{16},L_{17},L_{18}\).

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=.70cm,y=.78cm]
 \foreach \i in {1,...,18}{
   \node[font=\scriptsize,slate] at (\i,1.9) {\(\i\)};
   \draw[ink!45,rounded corners=1pt] (\i-.45,-1.68) rectangle (\i+.45,-1.12);
 }
 \draw[selected] (1-.45,1.01) rectangle (18+.45,1.58);
 \foreach \a/\b in {1/2,3/18}{
   \draw[selected] (\a-.45,.12) rectangle (\b+.45,.69);
 }
 \foreach \a/\b in {1/2,3/6,7/10,11/14,15/18}{
   \draw[selected] (\a-.45,-.77) rectangle (\b+.45,-.2);
 }
 \foreach \a in {3,7,11,15}
   \node[circle,fill=ink,inner sep=2pt] at (\a,-.485) {};
 \node[circle,fill=ink,inner sep=2pt] at (3,.405) {};
 \foreach \i in {1,...,18}
   \node[circle,fill=slate,inner sep=1.7pt] at (\i,-1.4) {};
 \foreach \y/\txt in {1.295/{level \(3\)},.405/{level \(2\), \(t_2=16\)},
                      -.485/{level \(1\), \(t_1=4\)},-1.4/{level \(0\), \(t_0=1\)}}
   \node[anchor=east,ink,font=\small] at (.3,\y) {\txt};
\end{tikzpicture}
\caption{The intervals of all levels for \(H=18\) and offset \(r=3\). Here \(\mu=3\),
and the only interval of level \(3\) is \([1,18]\). For \(i<3\), a dot marks each
index \(j\) with \(j\equiv r\pmod{t_i}\), and the intervals of level \(i\) start at
\(1\) and at the dots.}
\label{fig:nested}
\end{figure}
\FloatBarrier

\subsection{Recursive branching and running time}\label{sec:branch}

We present Algorithm~\ref{alg:sharp} as a deterministic branching procedure: each
\emph{guess} step exhaustively branches over all listed choices in fixed order,
continuing the remainder of the execution independently on each branch (so each
surviving branch of a child call continues into the next shallower sibling). Any branch
that fails a consistency check aborts immediately; if all branches abort across all
outer choices of Section~\ref{sec:anchors}, the algorithm reports that no solution
exists. In Algorithm~\ref{alg:sharp}, \(L_j\) denotes the guessed layer sets; in the
completeness proof they are shown to match the true layers of Section~\ref{sec:layers}.

Given fixed widths \(w_1,\ldots,w_H\), separator sizes \(z_1,\ldots,z_H\), offset
\(r\), and nested sets \(A_0,\ldots,A_{\mu-1}\), Algorithm~\ref{alg:sharp} processes
the nested intervals recursively from level \(\mu\) down to level \(0\), maintaining
\((C,U)\) as shared state along each branch and visiting children from deepest to
shallowest (so that all deeper layers are processed before each child is entered, as
required by Lemma~\ref{lem:local}). A call \textsf{Solve}\((i+1,a,c,S_{\mathrm{in}})\)
processes the level-\((i+1)\) interval \(J=[a,c]\), where \(S_{\mathrm{in}}\) is the
guessed starting layer \(L_a\) passed from the parent call (when \(a=1\), on a correct
branch the remaining active set \(U\) already equals \(W_{[1,c]}\), so no starting
layer is needed and we pass \(\varnothing\)).
For any level-\((i+1)\) interval \(J=[a,c]\), write
\(s_J=\sum_{j\in J,\; j\equiv r\bmod t_i} w_j\).
Whenever \(a>1\), we have \(a\equiv r\pmod{t_{i+1}}\) and hence
\(a\equiv r\pmod{t_i}\), so \(s_J\ge w_a\ge 1\).

\begin{algorithm}[!htb]
\caption{Nested-interval branching algorithm for \(H\ge 2\).}\label{alg:sharp}
\small
\begin{algorithmic}[1]
\Require Instance \((G,W,b)\), widths \((w_1,\ldots,w_H)\), separator sizes \((z_1,\ldots,z_H)\),
  offset \(r\), and nested sets \(W=A_0\supseteq A_1\supseteq\cdots\supseteq A_{\mu-1}\) with \(|A_i|=a_i\).
\Ensure A solution \(C\subseteq V(G)\setminus W\) with \(|C|\le b\), if any branch finds one.
\State \(C\gets\varnothing\);\quad \(U\gets W\);\quad \Call{Solve}{$\mu,1,H,\varnothing$} \label{ln:main}
\State \textbf{if} \(C\subseteq V(G)\setminus W\), \(|C|\le b\), \(U=\varnothing\), and \(G-C\) is acyclic \textbf{then return} \(C\); \textbf{else abort}. \label{ln:final}
\smallskip
\Procedure{Solve}{$i+1,a,c,S_{\mathrm{in}}$} \Comment{level \(i+1\in\{1,\ldots,\mu\}\), \(J=[a,c]\)}
  \If{\(a=1\)}
    \State \(S\gets A_i\cap U\);\quad \textbf{if} \(|S|\ne s_J\) \textbf{then abort}. \label{ln:first}
  \Else
    \State Construct \(\listB(G-C,S_{\mathrm{in}},U\cap A_i,s_J,d_J)\) (Lemma~\ref{lem:list}) and guess a set \(S\) from it. \label{ln:family}
  \EndIf
  \State Guess a partition of \(S\) into sets \(L_j\) of size \(w_j\) for the indices \(j\in J\) with \(j\equiv r\pmod{t_i}\); if \(a>1\) and \(L_a\ne S_{\mathrm{in}}\), \textbf{abort}. \label{ln:split}
  \For{each level-\(i\) child interval \(J'=[a',c']\subseteq J\) from deepest to shallowest}
    \If{\(i=0\)}
      \State \textbf{if} \(G-C\) has an arc with both endpoints in \(L_{a'}\) \textbf{then abort}. \label{ln:arc}
      \State Guess an important \(x\)--\(y\) separator \(Z\) of size \(z_{a'}\) in \((G-C)_{L_{a'}}\) (Proposition~\ref{prop:imp-sep}). \label{ln:sep}
      \State \(C\gets C\cup Z\);\quad \(U\gets U\setminus L_{a'}\) \label{ln:update}
    \Else
      \State \Call{Solve}{$i,a',c',L_{a'}$} \Comment{pass \(\varnothing\) when \(a'=1\)} \label{ln:rec}
    \EndIf
  \EndFor
\EndProcedure
\end{algorithmic}
\end{algorithm}
\FloatBarrier

\begin{proof}[Proof of Proposition~\ref{prop:sharp}]
First bound the partitioning step in line~\ref{ln:split}: since \(|J|\le t_{i+1}\) and
\(t_i\mid t_{i+1}\), the number of indices \(j\in J\) with \(j\equiv r\pmod{t_i}\) is
at most
\[
  \frac{t_{i+1}}{t_i}=\frac{\tau_{i+1}^2}{\tau_i^2}\le \tau_{i+1}^2=2^{2\tau_i}.
\]
Assigning each of the \(s_J\) vertices of \(S\) to one of these indices yields at most
\(2^{2\tau_i s_J}\) branches. At level \(i=0\), \(t_0=1\) makes every index \(j\in J\)
(including \(1\)) satisfy \(j\equiv r\pmod{t_0}\), so line~\ref{ln:split} determines
\(L_{a'}\) for every singleton child in lines~\ref{ln:arc}--\ref{ln:update}.

\emph{Completeness.}
Fix the layers \(L_1,\ldots,L_H\) and separators \(Z_H,\ldots,Z_1\) from
Section~\ref{sec:layers}, and consider the outer branch with their true widths
\(w_j=|L_j|\), separator sizes \(z_j=|Z_j|\), offset \(r\), and nested sets
\(A_0,\ldots,A_{\mu-1}\). We show by induction on the level \(i+1\in\{1,\ldots,\mu\}\)
that whenever \textsf{Solve}\((i+1,a,c,S_{\mathrm{in}})\) is entered with
\((C,U)=(C_{>c},U_c)\) and \(S_{\mathrm{in}}=L_a\) whenever \(a>1\), some branch of
the call exits with \((C,U)=(C_{>a-1},U_{a-1})\).

If \(a=1\), then \(U_c=W_{[1,c]}=W_J\), so line~\ref{ln:first} sets
\(S=A_i\cap W_J\). Otherwise \(a>1\), and Lemma~\ref{lem:local} with \(P=A_i\) yields
\(\reach_{G-(C_{>c}\cup Z_J)}(L_a)\cap U_c\cap A_i=W_J\cap A_i\), which by
Lemma~\ref{lem:list} belongs to the candidate family in line~\ref{ln:family}; the
branch choosing it recovers \(S=A_i\cap W_J\). Some branch of line~\ref{ln:split} then
assigns each terminal of \(A_i\cap W_J\) to its true layer \(L_j\)
(\(j\equiv r\pmod{t_i}\)), matching all widths and \(L_a=S_{\mathrm{in}}\) when
\(a>1\). Visiting the level-\(i\) children \(J'=[a',c']\) in decreasing order,
inductively at entry to \(J'\) we have \((C,U)=(C_{>c'},U_{c'})\), and when \(a'>1\)
(or \(i=0\)) the layer \(L_{a'}\) was just recovered in line~\ref{ln:split}. If
\(i=0\), Proposition~\ref{prop:imp-sep} includes the important separator \(Z_{a'}\) in
line~\ref{ln:sep}, so the branch choosing \(Z_{a'}\) advances \((C,U)\) to
\((C_{>a'-1},U_{a'-1})\); if \(i\ge 1\), the induction hypothesis on level \(i\) does
the same. Applying this claim to the root call \textsf{Solve}\((\mu,1,H,\varnothing)\)
produces \(C_*\) on some branch, which is returned in line~\ref{ln:final}.

\emph{Bounding the number of branches and running time.}
For fixed widths, separator sizes, and nested sets \(A_0,\ldots,A_{\mu-1}\), the
interval hierarchy and the order of all branching steps in Algorithm~\ref{alg:sharp}
are fixed in advance. Across all level-\((i+1)\) intervals \(J\), the sizes \(s_J\) sum
to \(a_i\), so the partitioning steps in line~\ref{ln:split} multiply to at most
\(\prod_{i<\mu} 2^{2\tau_i a_i}\le 2^{4h}\) by~\eqref{eq:anchor}. Across all \(H\)
singleton layers in line~\ref{ln:sep}, the separator guesses multiply to at most
\(\prod_{j=1}^H 4^{z_j}\le 4^b=2^{2b}\) by Proposition~\ref{prop:imp-sep}.

Now bound the candidate-family guesses in line~\ref{ln:family} at level \(i+1\) (for
intervals \(J=[a,c]\) with \(a>1\)). By Lemma~\ref{lem:list}, the candidate family for
\(J\) has size at most \(8^{d_J+s_J}\). Because the queried intervals \(J\) at level
\(i+1\) are pairwise disjoint, \(\sum_J d_J\le b\) and \(\sum_J s_J\le a_i\), so the
candidate-family guesses at level \(i+1\) multiply to at most \(8^{b+a_i}=2^{3b+3a_i}\).
Multiplying over all \(0\le i<\mu\) and using \(\mu\le\ls H\le\ls h\) and
\(\sum_{i<\mu} a_i\le\sum_{i<\mu}\tau_i a_i\le 2h\) from~\eqref{eq:anchor} yields
\[
  \prod_{i<\mu}\prod_J 8^{d_J+s_J}
  \le 2^{3b\mu + 3\sum_{i<\mu} a_i}
  \le 2^{3b\ls h + 6h}.
\]

Combining the partitioning, separator, and candidate-family branching factors shows
that for fixed widths, separator sizes, and nested sets, the product of branching
factors over all steps of Algorithm~\ref{alg:sharp} is at most \(2^{3b\ls h+O(h+b)}\).
The hierarchy has at most \(H\) intervals per level and hence \(O(\mu H)=O(h^2)\)
branching steps, so at most \(O(h^2)\cdot 2^{3b\ls h+O(h+b)}\) step executions occur
(including aborted branches). Each step takes \(2^{O(h+b)}\lin\) time (constructing a
candidate family via Lemma~\ref{lem:list}, enumerating at most
\(2^{2\tau_i a_i}\le 2^{4h}\) partitions in line~\ref{ln:split}, or enumerating
important separators via Proposition~\ref{prop:imp-sep}). Since the outer choices of
widths, separator sizes, and nested sets~\eqref{eq:nested-sets} contribute
\(2^{O(h+b)}\) branches, the total running time is \(2^{3b\ls h+O(h+b)}\lin\), and
soundness follows from line~\ref{ln:final}.
\end{proof}

\section{From compression to the full problem}\label{sec:full}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
After the preprocessing of Section~\ref{sec:prelim} (adding any removed self-loop
vertices back to the returned solution), we may assume \(D\) has no self-loops or
parallel arcs. Given a feedback vertex set \(W_0\) of size at most
\(k+1\), trying all at most \(2^{k+1}\) subsets \(I\subseteq W_0\) with \(|I|\le k\)
and solving each resulting disjoint compression instance (with \(h\le k+1\) and \(b\le k\)) by
Proposition~\ref{prop:sharp} takes \(2^{3k\ls k+O(k)}\lin\) time, since
\(\ls(k+1)\le\ls k+1\).

To obtain linear dependence on \(n+m\), we apply Theorem~\ref{thm:lrs}. Given a
feedback vertex set \(W_0\) of arbitrary size, return \(\varnothing\) if
\(W_0=\varnothing\). Otherwise, try budgets \(k'=0,1,\ldots,k\) in increasing order and
return the first solution found: starting from the acyclic graph \(D-W_0\) with empty
solution, insert the vertices of \(W_0\) one by one, adding each new vertex to the
current solution and compressing whenever its size reaches \(k'+1\) via the routine
above (aborting budget \(k'\) if compression fails).

Set \(\Psi(k)=2^{3k\ls k+ck}\) for an integer \(c\ge 1\) chosen large enough that each
compression call for budget \(k'\) takes \(O(\Psi(k')(n+m))\) time. Because
\(\ls 0=\ls 1=0\) and \(\ls k\) is nondecreasing, we have \(\Psi(k)\ge k\) and
\(\Psi(k)\ge 2\Psi(k-1)\) for all \(k\ge 1\). The geometric sum over
\(k'=0,\ldots,k\) therefore gives total compression time \(O(\Psi(k)|W_0|(n+m))\), and
Theorem~\ref{thm:lrs} solves DFVS in
\(O(k\Psi(k)(n+m))=2^{3k\ls k+O(k)}\lin=2^{O(k\ls k)}\lin\) time.
\end{proof}

\begin{corollary}\label{cor:arcs}
\textnormal{\dfas}, which asks for at most \(k\) arcs meeting every directed cycle,
can be solved deterministically in \(2^{O(k\ls k)}\lin\) time, and in \(\cost\lin\)
time via Theorem~\ref{thm:sharp}.
\end{corollary}

\begin{proof}
By the reduction of Lokshtanov, Ramanujan, and Saurabh~\cite{lrs} (subdividing each arc
into a new vertex and replacing each original vertex by \(k+1\) independent copies), an
instance of \dfas{} on \(n\) vertices and \(m\) arcs reduces in \(O(k(n+m))\) time to
an equivalent instance of DFVS with \((k+1)n+m\) vertices and \(2(k+1)m\) arcs.
Applying Theorem~\ref{thm:main} (respectively, Theorem~\ref{thm:sharp}) to the
resulting digraph yields the claimed running times.
\end{proof}

\paragraph{AI disclosure.}
The author initially developed a \(2^{O(k\sqrt{\log k})}\lin\)-time algorithm through
iterative discussion with OpenAI's GPT-Astra 6.2. Building on that, OpenAI's
GPT-Astra 6.3 found the key technical arguments yielding the \(\cost\lin\) bound, and
the author subsequently simplified the proof through iterative discussion with
GPT-Astra 6.3. OpenAI's GPT-Astra 6.2, GPT-Astra 6.3, Anthropic's Claude Opus 5.5, and
Google's Gemini 4 Neon were also used for revising the manuscript and creating the TikZ
figures. The author takes full responsibility for the contents of the paper.

\phantomsection
\addcontentsline{toc}{section}{References}
\newcommand{\etalchar}[1]{$^{#1}$}

\clearpage
\appendix
\section{Sharpening the exponent}\label{app:count}

The analysis of Algorithm~\ref{alg:sharp} in Section~\ref{sec:sharp} used the
\(8^{d+s}\) bound of Lemma~\ref{lem:list} for its candidate families, yielding the
factor \(2^{3b\ls h}\) in Proposition~\ref{prop:sharp} and hence
Theorem~\ref{thm:main}. In this appendix we
prove a sharper size bound on the same candidate families with leading factor \(2^d\),
and apply it to the analysis of Algorithm~\ref{alg:sharp} to prove
Theorem~\ref{thm:sharp}. Randomization is used only to prove the counting bound;
Algorithm~\ref{alg:sharp} itself is unchanged.

\begin{theorem}\label{thm:trace}
Let \(p=d+s\) with \(s\ge 1\). The family \(\listB(K,S,T,s,d)\) constructed in the
proof of Lemma~\ref{lem:list} satisfies
\[
  |\listB(K,S,T,s,d)|\le 2^{p+1}\binom{2p}{s}.
\]
In particular, \(|\listB(K,S,T,s,d)|\le 2^{d+O(s\log(2p/s))}\).
\end{theorem}

\begin{proof}
Write \(\listB=\listB(K,S,T,s,d)\).

\emph{The network.}
Starting from \(K\), build a directed network with unit-capacity arcs, source \(x\),
and sink \(y\): replace each vertex \(v\in V(K)\) by an input \(v_{\mathrm{in}}\) and
an output \(v_{\mathrm{out}}\) joined by an arc
\(v_{\mathrm{in}}\to v_{\mathrm{out}}\), redirect every arc \(u\to v\) of \(K\) to
\(u_{\mathrm{out}}\to v_{\mathrm{in}}\), add an arc \(x\to u_{\mathrm{in}}\) for
every \(u\in S\), and for every \(t\in T\) add a \emph{marked} arc
\(t_{\mathrm{out}}\to y\) labeled \(t\). The arcs entering \(y\) are precisely the
marked arcs. Let \(c_0(Y)\) denote the number of arcs leaving a vertex set \(Y\) in
this initial network.

For each set \(B\in\listB\), fix an important separator \(Q^*\) of size at most \(p\)
in \(K'\) that generated \(B\). Deleting the split arc
\(v_{\mathrm{in}}\to v_{\mathrm{out}}\) for each \(v\in Q^*\cap V(K)\) and the marked
arc labeled \(t\) for each gate \(g_t\in Q^*\) removes at most \(p\) arcs. Let \(R\) be
the set of vertices reachable from \(x\) after deleting these arcs. Then
\begin{enumerate}[label=(R\arabic*),leftmargin=*,itemsep=1pt,topsep=3pt]
\item\label{it:R1} \(x\in R\) and every vertex of \(R\) is reachable from \(x\) along a
  path internal to \(R\), while \(y\notin R\) because \(Q^*\) separates \(x\) from
  \(y\) in \(K'\);
\item\label{it:R2} \(c_0(R)\le p\), since every arc leaving \(R\) was deleted;
\item\label{it:R3} \(t_{\mathrm{out}}\in R\) for every \(t\in B\).
\end{enumerate}
Only the existence of a set \(R\) satisfying~\ref{it:R1}--\ref{it:R3} is used in the
counting argument.

\emph{The random process.}
We define a randomized process on the network that outputs a set \(M\subseteq T\) of
recorded marks such that
\begin{equation}\label{eq:prob}
  \Pr(B\subseteq M\text{ and }|M|\le 2p)\ge 2^{-p-1}
  \qquad\text{for every }B\in\listB.
\end{equation}
This immediately implies the theorem: since each outcome \(M\) of size at most \(2p\)
contains at most \(\binom{2p}{s}\) subsets of size \(s\),
\[
  2^{-p-1}|\listB|
  \le \sum_{B\in\listB}\Pr(B\subseteq M\text{ and }|M|\le 2p)
  = \mathbb{E}\!\left[\mathbf{1}_{\{|M|\le 2p\}}\sum_{B\in\listB}\mathbf{1}_{\{B\subseteq M\}}\right]
  \le \binom{2p}{s},
\]
yielding \(|\listB|\le 2^{p+1}\binom{2p}{s}\), and since
\(\binom{2p}{s}\le (2ep/s)^s\), we also obtain
\(|\listB|\le 2^{d+O(s\log(2p/s))}\).

Expanding the farthest minimum-cut side to track minimum-cut growth is a standard tool
in directed cut problems and fault-tolerant reachability~\cite{chen,bcr,klmpw}; here
we randomize it to produce \(M\). Let \(V_0\) and \(E_0\) be the initial vertex and
arc sets of the network, and write \(c(Y)\) for the number of surviving arcs leaving a
vertex set \(Y\) (after any erasures made so far). Because the directed cut function
\(c\) is submodular, for any set \(X\subseteq V_0\setminus\{y\}\) the union of all
minimizers of \(c(Y)\) over \(X\subseteq Y\subseteq V_0\setminus\{y\}\) is again a
minimizer; hence there is a unique largest minimizing set (the farthest minimum-cut
side~\cite{bcr}), and every strict superset of it avoiding \(y\) has strictly larger
cut value.

Initially choose \(A_{\mathrm{init}}\) to be the unique largest minimizer of \(c\)
containing \(x\) and avoiding \(y\), and set \(A\gets A_{\mathrm{init}}\) and
\(M\gets\varnothing\). Throughout the process, write \(\lambda=c(A)\). While at least
one boundary arc \(e=(u,v)\) leaves \(A\) (\(u\in A\), \(v\notin A\)), take the first
such arc in a fixed deterministic ordering of \(E_0\) and proceed as follows:
\begin{itemize}[itemsep=1pt,topsep=3pt]
\item If \(e\) is marked (so \(v=y\)), record its label in \(M\) and erase \(e\).
\item Otherwise (\(v\ne y\)), let \(A'\) be the unique largest minimizer of \(c\)
  containing \(A\cup\{v\}\) and avoiding \(y\), and set \(\Delta=c(A')-c(A)\). With
  probability \(\Delta/(1+\Delta)\), erase \(e\); with probability \(1/(1+\Delta)\),
  \emph{expand} by setting \(A\gets A'\). These probabilities are chosen so that the
  expected change in the cut value at an unmarked step is zero.
\end{itemize}
Throughout the process, the cut invariant
\begin{equation*}\tag{\(\dagger\)}\label{eq:cutinv}
  c(Y)>c(A)\qquad\text{for every \(Y\) with \(A\subsetneq Y\subseteq V_0\setminus\{y\}\)}
\end{equation*}
persists: it holds initially by the choice of \(A_{\mathrm{init}}\); erasing a boundary
arc \(e=(u,v)\) lowers \(c(A)\) by \(1\) and lowers \(c(Y)\) by at most \(1\); and
expanding replaces \(A\) by the largest minimizer \(A'\) containing \(A\cup\{v\}\) and
avoiding \(y\), restoring~\eqref{eq:cutinv}. In particular, \(\Delta\ge 1\) at every
unmarked step, while \(\lambda\) changes by \(-1\) on erasure and by \(+\Delta\) on
expansion. Each step either erases an arc or strictly enlarges \(A\), so the process
terminates within at most \(|V_0|+|E_0|\) steps, with empty boundary and \(\lambda=0\).

\emph{The guided process.}
Now fix \(B\in\listB\) and a witness set \(R\) satisfying~\ref{it:R1}--\ref{it:R3}.
Consider a \emph{guided} version of the process that forces expansion to \(A'\)
whenever both endpoints of the boundary arc \(e=(u,v)\) lie in \(R\), and uses the
original probabilities otherwise. Since \(y\notin R\), every forced arc is unmarked,
and no original arc with both endpoints in \(R\) is ever erased. By~\ref{it:R1}, every
vertex of \(R\) therefore remains reachable from \(x\) along paths internal to \(R\);
as the final set \(A_{\mathrm{end}}\) contains \(x\) and has empty boundary, we have
\(R\subseteq A_{\mathrm{end}}\). By~\ref{it:R3}, every \(t\in B\) satisfies
\(t_{\mathrm{out}}\in A_{\mathrm{end}}\), so its marked arc into \(y\) must have been
erased and \(t\) recorded in \(M\), giving \(B\subseteq M\) in every run of the
guided process.

\emph{Growth in forced expansions.}
Let \(\lambda_0=c(A_{\mathrm{init}})\) and let \(D_F\) be the sum of \(\Delta\) over
all forced expansions in a run of the guided process. We show that
\begin{equation}\label{eq:forced}
  D_F\le p-\lambda_0.
\end{equation}
Define the potential \(\Phi(A)=c_0(R\cap A)\). Erasure does not change \(A\) or
\(\Phi(A)\). When \(A\) expands to \(A'\), every previously erased arc \((a,b)\) left
an earlier source set (so \(a\in A\subseteq A'\)) and cannot have both \(a,b\in R\);
hence it leaves \(R\cap A\) if and only if \(a\in R\), which is also if and only if it
leaves \(R\cap A'\). Thus
\[
  \Phi(A')-\Phi(A)=c(R\cap A')-c(R\cap A)
  \ge c\bigl(A\cup(R\cap A')\bigr)-c(A)\ge 0,
\]
where the first inequality is submodularity of \(c\) applied to \(A\) and \(R\cap A'\)
(using \(A\cap(R\cap A')=R\cap A\)) and the second is~\eqref{eq:cutinv}. At a forced
expansion along \(e=(u,v)\) with \(u,v\in R\), we have \(v\in R\cap A'\), so
\(A\cup(R\cap A')\) contains \(A\cup\{v\}\) and avoids \(y\). By the minimality of
\(A'\), it follows that \(c\bigl(A\cup(R\cap A')\bigr)\ge c(A')\), and hence
\(\Phi(A')-\Phi(A)\ge c(A')-c(A)=\Delta\). Initially \(x\in R\cap A_{\mathrm{init}}\)
and \(y\notin R\cap A_{\mathrm{init}}\), so \(\Phi(A_{\mathrm{init}})\ge \lambda_0\);
at termination, \(R\subseteq A_{\mathrm{end}}\) and~\ref{it:R2} give
\(\Phi(A_{\mathrm{end}})=c_0(R)\le p\), proving~\eqref{eq:forced}.

\emph{The size of \(M\).}
Let \(N=|M|\) be the total number of recorded marks at termination of the guided
process. At each step, recording a mark changes \(\lambda\) by \(-1\), a forced
expansion changes \(\lambda\) by \(+\Delta\), and an unforced random step has
conditional expected change
\((-1)\cdot\frac{\Delta}{1+\Delta}+\Delta\cdot\frac{1}{1+\Delta}=0\). Summing
expected changes over at most \(|V_0|+|E_0|\) steps (ending with \(\lambda=0\)) gives
\[
  0=\lambda_0+\mathbb{E}[D_F]-\mathbb{E}[N],
  \qquad\text{so}\qquad
  \mathbb{E}[N]=\lambda_0+\mathbb{E}[D_F]\le p
\]
by~\eqref{eq:forced}. By Markov's inequality, \(\Pr_{\mathrm{guided}}(N\le 2p)\ge 1/2\).
Figure~\ref{fig:experiment} illustrates the guided process on a small network.

\emph{Comparison of the two processes.}
Because the original and guided processes differ only at the forced expansions, where
the original process expands with probability \(1/(1+\Delta)\ge 2^{-\Delta}\) (as
\(1+\Delta\le 2^\Delta\) for every integer \(\Delta\ge 1\)), every execution
\(\omega\) of the guided process satisfies
\[
  \Pr(\omega)
  =\left(\prod\frac{1}{1+\Delta}\right)\Pr\nolimits_{\mathrm{guided}}(\omega)
  \ge 2^{-D_F(\omega)}\Pr\nolimits_{\mathrm{guided}}(\omega)
  \ge 2^{-p}\Pr\nolimits_{\mathrm{guided}}(\omega),
\]
where the product ranges over the forced expansions of \(\omega\) and the last step
uses~\eqref{eq:forced}. Summing over guided executions with \(N\le 2p\), all of which
satisfy \(B\subseteq M\), yields~\eqref{eq:prob}.
\end{proof}

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
  gone/.style={draw=black!38,densely dashed,line width=.6pt},
  markedarc/.style={arc,draw=rust},
  lab/.style={font=\small,inner sep=1.5pt}]
\foreach \i in {0,1,2}{
 \begin{scope}[xshift={5.45*\i cm}]
   % the set A
   \ifnum\i=2
     \draw[selected] (-.5,-2.38) rectangle (3.1,.5);
   \else
     \draw[selected] (-.5,-.5) rectangle (3.1,.5);
   \fi
   \node[terminal,live] (x) at (0,0) {\(x\)};
   \node[ordinary,live] (v) at (1.3,0) {\(v\)};
   \node[ordinary,live] (u1) at (2.6,0) {\(u_1\)};
   \node[ordinary] (w) at (1.3,-1.45) {\(w\)};
   \node[ordinary] (u2) at (2.6,-1.0) {\(u_2\)};
   \node[ordinary] (u3) at (2.6,-1.9) {\(u_3\)};
   \node[terminal] (y) at (4.25,-.95) {\(y\)};
   \draw[patharc] (x) -- (v);
   \draw[patharc] (v) -- (u1);
   \draw[arc] (w) -- (u2);
   \draw[arc] (w) -- (u3);
   \ifnum\i=1 \draw[gone] (v) -- (w); \else \draw[arc] (v) -- (w); \fi
   % marked arcs
   \ifnum\i=0
     \draw[markedarc] (u1) -- (y) node[lab,pos=.5,above right=-1pt,text=rust] {\(t_1\)};
   \else
     \draw[gone] (u1) -- (y) node[lab,pos=.5,above right=-1pt,text=black!55] {\(t_1\)};
   \fi
   \ifnum\i=2
     \draw[gone] (u2) -- (y) node[lab,pos=.42,above,text=black!55] {\(t_2\)};
     \draw[gone] (u3) -- (y) node[lab,pos=.5,below right=-1pt,text=black!55] {\(t_3\)};
   \else
     \draw[markedarc] (u2) -- (y) node[lab,pos=.42,above,text=rust] {\(t_2\)};
     \draw[markedarc] (u3) -- (y) node[lab,pos=.5,below right=-1pt,text=rust] {\(t_3\)};
   \fi
   \ifcase\i
     \node[tag] at (2.0,.95) {forced expansion at \(x\to v\)};
     \node[tag] at (2.0,-2.85) {\(M=\varnothing\), \(\lambda=2\)};
   \or
     \node[tag] at (2.0,.95) {\(v\to w\) erased};
     \node[tag] at (2.0,-2.85) {probability \(1/2\): \(M=\{t_1\}\)};
   \or
     \node[tag] at (2.0,.95) {expansion at \(v\to w\)};
     \node[tag] at (2.0,-2.85) {probability \(1/2\): \(M=\{t_1,t_2,t_3\}\)};
   \fi
 \end{scope}
}
\end{tikzpicture}
\caption{The guided process in the proof of Theorem~\ref{thm:trace} on a small network
with three marked arcs, for \(B=\{t_1\}\) and \(R=\{x,v,u_1\}\) (thick outlines), so
that \(c_0(R)=2\). The shaded box is \(A\), and erased arcs are dashed. The process
starts with \(A=\{x\}\) and \(\lambda_0=1\). The arc \(x\to v\) has both ends in \(R\),
so the expansion at it is forced; it gives \(A=\{x,v,u_1\}\) with \(\Delta=1\) (left).
The next arc \(v\to w\) leaves \(R\), and again \(\Delta=1\). With probability \(1/2\)
the arc is erased, and then only \(t_1\) is recorded (middle). With probability
\(1/2\) the set \(A\) grows to all vertices except \(y\), and then \(t_1,t_2,t_3\) are
recorded (right). In both cases \(B\subseteq M\) and \(D_F=1\), and the expected size
of \(M\) is \(2=\lambda_0+D_F\).}
\label{fig:experiment}
\end{figure}

\paragraph{Remark (The case \(s=1\)).}
The maximum possible size of \(\listB(K,S,T,1,d)\) is exactly \(2^d\), and both bounds
are closely tied to Baswana, Choudhary, and Roditty~\cite{bcr}. For the lower bound,
adapt the binary-tree construction of~\cite{bcr}: take a complete binary out-tree of
depth \(d\) and subdivide every arc by an unprotected vertex, letting \(S\) consist of
the root and \(T\) of the \(2^d\) leaves. Deleting the \(d\) subdivision vertices on
branches off a root-to-leaf path makes the corresponding leaf the only reachable vertex
of \(T\). For the upper bound, let \(\{t\}\in\listB(K,S,T,1,d)\) and let \(R\) satisfy
\ref{it:R1}--\ref{it:R3} for \(p=d+1\). Delete every arc leaving \(R\) except the
marked arc of \(t\); there are at most \(d\) such arcs, and after their deletion every
\(x\)--\(y\) path uses the marked arc of \(t\), while \(y\) remains reachable from
\(x\). Hence this arc must belong to every \(d\)-fault-tolerant single-source
reachability subgraph, and the \(2^d\) indegree bound of~\cite[Theorem~2]{bcr} gives
\(|\listB(K,S,T,1,d)|\le 2^d\).

\begin{proof}[Proof of Theorem~\ref{thm:sharp}]
We re-evaluate only the candidate-family guesses in line~\ref{ln:family} of
Algorithm~\ref{alg:sharp} using Theorem~\ref{thm:trace} in place of the \(8^{d+s}\)
bound of Lemma~\ref{lem:list}. For each level-\((i+1)\) interval \(J=[a,c]\) with
\(a>1\), we have \(s_J\ge w_a\ge 1\), so Theorem~\ref{thm:trace} bounds the candidate
family for \(J\) by at most \(N_J=2^{d_J+O(s_J\log(2(d_J+s_J)/s_J))}\) sets. Since
\(1+x\le \tau_i(1+x/\tau_i)\le \tau_i e^{x/\tau_i}\) for all \(x\ge 0\) and
\(\log\tau_i\le\tau_i\), taking \(x=d_J/s_J\) gives
\[
  \log N_J
  \le d_J + O\!\left(s_J + s_J\log\!\left(1+\frac{d_J}{s_J}\right)\right)
  \le d_J + O\!\left(\tau_i s_J + \frac{d_J}{\tau_i}\right),
\]
where the hidden constant is absolute (independent of \(i\)). Because the queried
intervals \(J\) at level \(i+1\) are pairwise disjoint, \(\sum_J s_J\le a_i\) and
\(\sum_J d_J\le b\), so summing over \(J\) gives
\(\sum_J \log N_J\le b+O(\tau_i a_i + b/\tau_i)\). Summing over all \(0\le i<\mu\) and
using \(\mu\le\ls H\le\ls h\),~\eqref{eq:anchor}, and \(\sum_{i<\mu}1/\tau_i\le 2\)
yields
\[
  \sum_{i<\mu}\sum_J \log N_J
  \le b\mu + O\!\left(\sum_{i<\mu}\tau_i a_i + b\sum_{i<\mu}\frac{1}{\tau_i}\right)
  \le b\ls h + O(h+b),
\]
so all candidate-family guesses multiply to at most \(2^{b\ls h+O(h+b)}\). Every other
branching factor and per-step time bound in the proof of Proposition~\ref{prop:sharp} is
unchanged (each candidate family is still enumerated in \(2^{O(h+b)}\lin\) time by
Lemma~\ref{lem:list}), so Algorithm~\ref{alg:sharp} solves disjoint compression in
\(2^{b\ls h+O(h+b)}\lin\) time.

Repeating the proof of Theorem~\ref{thm:main} in Section~\ref{sec:full} with this
disjoint-compression bound and \(\Psi(k)=2^{k\ls k+ck}\) for a sufficiently large
integer \(c\ge 1\) (which satisfies \(\Psi(k)\ge k\) and \(\Psi(k)\ge 2\Psi(k-1)\) for
all \(k\ge 1\)) solves DFVS via Theorem~\ref{thm:lrs} in
\(O(k\Psi(k)(n+m))=\cost\lin\) time.
\end{proof}
\end{document}